\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{highlight}{RGB}{10,85,97}
\newcommand{\runningtitle}{Two binary coset relations for prescribed field requirements}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Two Binary Coset Relations for Prescribed Field Requirements in Polynomial Calculus},
  pdfkeywords={Proof complexity, polynomial calculus, coset constraints, finite fields}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\PP}{\mathcal P}
\newcommand{\calD}{\mathcal D}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\operatorname{pr}}
\begin{document}
\title{Two Binary Coset Relations for Prescribed\\[2pt]Field Requirements in Polynomial Calculus}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
Which field characteristics suffice for a short refutation by
polynomial calculus with resolution? Fix a finite nonempty list
of primes. We construct two binary coset relations on one
finite group that realize every nonconstant monotone Boolean
function of the available primes. Both projections of each
relation are full. On each graph of a common sequence of simple connected cubic
bipartite graphs with fixed labels, changing the directions of a bounded number of edges selects the
function. If the smallest sufficient subset has size $k$, exactly
$k-1$ shared clauses suffice and are necessary for polynomial cost
without branching. One batch suffices. On an insufficient set,
even clause exchange combined with branching costs exponentially
much. For at least two primes, two relations and maximum degree
three are both necessary for universality. A metabelian group
suffices. Over Abelian groups, the functions with this exponential
gap are precisely disjunctions of individual primes. We show why
the last conclusion changes if hardness is required only infinitely
often.
\end{abstract}


\section{Which fields suffice for a short proof?}

Suppose three provers work in characteristics two, three and
five. Can a contradiction have short proofs with the first two
together or the third alone, yet require exponential cost with
just the first or just the second? Can we then make any two
sufficient and each singleton insufficient while keeping the
same graph and relation labels?

Both answers are affirmative. For $S\subseteq\{2,3,5\}$ consider
\[
 f(S)=\ind[\,\{2,3\}\subseteq S\ \text{or}\ 5\in S\,],
 \qquad g(S)=\ind[\,|S|\ge2\,].
\]
Table~\ref{tab:law} gives the minimum number of clauses that must
be shared in a polynomial-cost proof without branching. A dash
means that even with branching and unrestricted clause exchange
the cost is exponential.
\begin{table}[H]
\centering
\begin{tabular}{lccccc}
\toprule
Rule & $\{2\}$ or $\{3\}$ & $\{5\}$ & $\{2,3\}$ & $\{2,5\}$ or $\{3,5\}$ & $\{2,3,5\}$\\
\midrule
$f$ & --- & 0 & 1 & 0 & 0\\
$g$ & --- & --- & 1 & 1 & 1\\
\bottomrule
\end{tabular}
\caption{Changing from $f$ to $g$ reverses only a bounded number
of edges. The two inputs are both unsatisfiable.}
\label{tab:law}
\end{table}

\subsection{Networks and proof costs}

A binary coset constraint on a finite group $G$ specifies an ordered
pair of distinct variables and a left coset of a subgroup of
$G^2$. We say it has \emph{full projections} if each coordinate
projection equals $G$. On a labelled undirected graph, orienting
an edge specifies which argument goes first. Reversing an edge
does not change its label. Each variable takes one group element
as its value. The direct encoding uses one bit per possible value.

For a prime $p$ the corresponding method uses polynomial calculus
with resolution (PCR) over $\F_p$. In a \emph{flat} proof each
shared clause is certified by one method. A final certificate
uses one method and may refer to the shared clauses.
A \emph{hybrid} proof also permits branching on input bits.
A \emph{case} proof branches without sharing clauses.
We charge all certificates and count monomials in expanded
form. Section~\ref{sec:model} gives the precise conventions.

\begin{theorem}[Two relations]\label{thm:main}
Fix a finite nonempty set $\PP$ of primes. There are a finite
group $G$, two binary full-projection cosets $A,B$ on $G$ and
a sequence of simple connected cubic bipartite graphs of orders
$n\to\infty$ with edges labelled by $A,B$ satisfying the following.
For every monotone function
\begin{equation}\label{eq:law}
 f:2^\PP\longrightarrow\{0,1\},\qquad
 f(\varnothing)=0,\qquad f(\PP)=1,
\end{equation}
one can orient each graph to give an inconsistent network.
On each graph the orientations for all $f$ agree outside one
common set of $O(1)$ edges. The direct CNFs have size $\Theta(n)$
and bounded variable occurrence.

For every nonempty $S\subseteq\PP$ the following hold.
\begin{enumerate}
\item If $f(S)=1$, put $k=\min\{|J|:J\subseteq S,\ f(J)=1\}$.
There is a flat proof with $k-1$ published clauses in at most
one batch and $O(1)$ published literal occurrences. There is also
a case proof with $O(1)$ nodes. Both have cost $O(n\log n)$ and
certificate degree at most $|G|$. Any hybrid proof with $j$
publications and $r$ leaves such that $j+r<k$ costs
$\exp(\Omega(n))$.
\item If $f(S)=0$, every hybrid proof costs $\exp(\Omega(n))$,
without a cap on clause width, certificate degree, number of
publications or tree depth.
\end{enumerate}
One may take $G$ metabelian with prime divisors exactly $\PP$.
Alternatively one may take $G$ with no Abelian composition factors.
Constants may depend on $\PP$ and the choice of construction.
\end{theorem}

A flat proof has one leaf, giving the exact threshold $k-1$.
A case proof of subexponential cost needs at least $k$ leaves,
hence depth at least $\lceil\log_2 k\rceil$. We do not claim
that this depth bound is attained. The alphabet, although
independent of $n$ and $f$, can be very large.

\subsection{Sharp restrictions}

Call a family a \emph{realization with an exponential gap} of
\eqref{eq:law} if each nonempty $S$ with $f(S)=1$ admits
polynomial-cost flat and case proofs, and every nonempty $S$
with $f(S)=0$ has hybrid cost $\exp(\Omega(n))$ for all
sufficiently large members. All families below have polynomial
input length in the number $n$ of vertices.

\begin{theorem}[One relation and degree two]\label{thm:limits}
For a fixed finite group, inconsistent networks using only one
binary full-projection coset have linear-cost, bounded-degree PCR
refutations over every field. The same conclusion holds for
arbitrary fixed binary relations on a simple graph of maximum
degree two.
\end{theorem}

Thus, when $|\PP|\ge2$, neither restriction permits all the
laws in \eqref{eq:law} with an exponential gap. It suffices to
consider a law with one nonempty insufficient set. With just one
prime there is no such set.

\begin{theorem}[Abelian groups]\label{thm:abelian}
On inconsistent binary coset networks over a fixed finite Abelian
group, let $s$ be the minimum hybrid cost for a fixed nonempty
set $S$ and let $s_p$ be the minimum cost of one PCR refutation
over $\F_p$. Along any such sequence with $n\to\infty$,
\begin{equation}\label{eq:subexp}
 \log(2+s)=o(n)\quad\Longleftrightarrow\quad
        \min_{p\in S}\log(2+s_p)=o(n).
\end{equation}
The minimum on the right is taken separately for each instance.
The laws in \eqref{eq:law} realizable with an exponential gap
over finite Abelian groups are exactly
\begin{equation}\label{eq:or}
     f_T(S)=\ind[S\cap T\ne\varnothing],
        \qquad\varnothing\ne T\subseteq\PP.
\end{equation}
All these disjunctions admit the common graph and two relations
of Theorem~\ref{thm:main} with one Abelian group.
\end{theorem}

In particular a metabelian group has the least possible derived
length for universality when $|\PP|\ge2$. The eventual lower bound
matters. Section~\ref{sec:often} shows that if exponential cost
is required only on an infinite subsequence for each false set,
all the laws are possible already over Abelian groups.

\subsection{Relation to earlier results}

The characterization for arbitrary CNFs in
\cite[Theorem~1.1]{LiM} allows the exchange and case laws
to differ. We realize the diagonal choice where they agree.
The question here is how much of the input can be fixed while
the law varies. Our lower bound specializes the simultaneous
restriction and transport arguments of
\cite[Lemma~5.1 and Theorem~5.2]{LiW}. We give a self-contained
proof on the final input coordinates.

The use of Tseitin systems to distinguish field characteristics
goes back to Buss et al.~\cite{BGIP}. Berkholz and Grohe
\cite[proof of Theorem~6.1 in the full version]{BG} couple
two moduli using a unary non-group constraint.
Lichter and Pago \cite[Section~6]{LP} encode a disjunction
of two Tseitin instances as a binary $S_{18}$-coset CSP for
affine integer relaxations. The draft \cite{Duvet} gives a
semidirect-product selector for two moduli. Its charge formula
contains the one used here, as detailed in
Section~\ref{sec:source}. We use several such computations to
require a prescribed set of characteristics, and preserve the
PCR bounds through an encoding by two full-projection relations.

Group cosets are preserved by the Mal'tsev operation $xy^{-1}z$.
Their polynomial-time decision procedure \cite{BD} concerns
a different cost from certification in a specified calculus.
Kazda proved that a single digraph admitting a Mal'tsev
polymorphism has a majority polymorphism \cite{Kazda}.
Section~\ref{sec:sharp} gives a direct linear-cost PCR proof
in the full-projection coset case. Section~\ref{sec:binary}
uses the hidden variable encoding \cite[Section~2.2.2]{SS}
and a second construction based on centralizers in wreath
products \cite{Wreath}.

\section{Proofs on the direct encoding}\label{sec:model}

A network vertex is one group-valued variable. For a variable $v$
and each value $g$ take a Boolean bit $X_{v,g}$.
Write one disjunction of all bits of $v$ and all pairwise
exclusions. For an edge $(u,v)$ forbid each disallowed pair
$(a,b)$ by $\neg X_{u,a}\vee\neg X_{v,b}$. All bits refer to
the final group. Auxiliary variables of the construction are
ordinary vertices of this input. There is no rule for introducing
new bits during a proof.

\paragraph{Individual certificates.}
We use the twin-variable convention of \cite{ABRW}.
The symbols for a bit are $X,\bar X$. For a clause $C$ let
$P_C$ be the product of its falsifying symbols, $\bar X$ for
a positive literal and $X$ for a negative one. The equations
are $P_C=0$ for premise clauses, $Z^2-Z=0$ for every symbol and
$X+\bar X-1=0$. Lines are formal polynomials asserted to vanish.
One may take linear combinations of two lines and multiply a
line by one symbol. A refutation ends in $1$. Degree is the
maximum total degree as written, before reduction. Cost counts
lines plus expanded monomial occurrences, including used premises.
Coefficients have unit cost. Derived lines may be reused.

\paragraph{Publications and branches.}
All methods used in a proof must have characteristics in $S$.
To certify $C$ one method refutes the available clauses with
the units falsifying $C$. Only $C$ is passed on. Charge the
certificate plus $1+|C|$. In a binary tree each node may publish
a list from the input, its path units, publications of ancestors,
and earlier entries at that node. It then queries an unassigned
input bit or, at a leaf, supplies a refutation in one available
field. The children receive opposite units.
Here unassigned means not queried earlier on this path. Siblings do not
communicate. Count all nodes, publications and leaf certificates.
Flat proofs have one node. Entries in a simultaneous batch cannot
use one another. Case proofs have no publications. We keep path
units explicitly. The exponential cost lower bounds also permit simplification of
clauses by the path assignment. For cost comparisons
$\log$ denotes the natural logarithm.

\begin{lemma}[Local calculation]\label{lem:local}
Over any field one may derive $\sum_g X_{v,g}=1$ in degree
at most $\max\{2,|G|\}$. If a linear equation in the indicators of $s$ vertices
is true on every assignment satisfying a local network on these
vertices, it has a derivation in degree at most
$\max\{s,|G|,2\}$. One may include units and positive disjunctions
of values of a single vertex among the local constraints.
For bounded $s,|G|$ the cost is bounded.
\end{lemma}
\begin{proof}
For a list of distinct indicators $X_1,\ldots,X_j$ at one
vertex derive $\prod_{i\le j}\bar X_i=1-\sum_{i\le j}X_i$
by multiplying the preceding identity by $\bar X_j$ and using
complementarity and pairwise exclusions. Apply this to the full
list and to each allowed sublist. A sublist of total mass one
excludes every outside value by multiplication by that indicator.
Thus all forbidden singletons and pairs are available.

For a fixed value at one vertex, sum over the remaining vertices
using their normalizations to express its indicator as the sum of
the complete tuple monomials extending it. Expand the constant
one in the same way. Each illegal tuple vanishes by a forbidden
singleton or pair. Coefficients on all legal tuples vanish by
hypothesis. Each multiplication by a sum here and below is done
term by term and the results are added.
\end{proof}

For a function $h$ of a group element write
$[h]_v=\sum_{g\in G}h(g)X_{v,g}$, componentwise for vectors.
This notation will let us sum equations over an entire graph
using only local derivations and linear combinations.

\section{Requiring several characteristics at once}\label{sec:source}

We first allow several domain groups and relations of bounded
arity. Every row will be a coset projecting onto each of its
domains. The graph carrying an individual flow is distinct from
the final constraint graph.

Use copies of a connected simple regular expander $X$ on $m$
vertices of fixed degree at least three. We need only that every
set of between $m/4$ and $3m/4$ vertices has at least $\gamma m$
boundary edges for some fixed $\gamma>0$. Such families exist,
for example by \cite{Boll}. Orient each edge arbitrarily. Let
$\eps_{ve}$ be $+1$ at the head and $-1$ at the tail and write
$\partial_v u=\sum_{e\ni v}\eps_{ve}u_e$.
Over an Abelian group, equations $\partial_v u=b_v$ are soluble
exactly when $\sum_v b_v=0$. Necessity follows by addition, and
sufficiency by setting the non-tree edges to zero and solving
from the leaves of a spanning tree.

\subsection{A quotient value forced by a flow}

For distinct primes $p,q$ let $V=\F_p^q$ with basis $e_i$ indexed
by $i\in\F_q$. Let $\rho(t)e_i=e_{i+t}$ and set
\[
 H_{p,q}=V\rtimes\F_q,\qquad
 (u,t)(u',t')=(u+\rho(t)u',t+t'),\qquad
 d_b(t)=b-\rho(t)b .
\]
The second coordinate, called the tag, is an additive quotient.
The following identity makes the conditional flow row below a subgroup.
\begin{equation}\label{eq:cross}
 d_b(t+t')=d_b(t)+\rho(t)d_b(t').
\end{equation}

Take $g_e=(u_e,t_e)\in H_{p,q}$ on every edge. Set $b_v=e_0$ at
one vertex $v_0$ and $b_v=0$ elsewhere. At every vertex require
\begin{equation}\label{eq:switch}
 t_e=t \quad(e\ni v),\qquad \partial_v u=d_{b_v}(t).
\end{equation}
Here $t$ denotes the common value in this row.
We call this network a switch. Its distinguished tag will be
the only information needed from it in a short flat proof.

\begin{lemma}\label{lem:switch}
Each row of \eqref{eq:switch} is a subgroup with full projections.
The network forces the tag of any designated edge to be zero.
Fixing all tags to $1$ leaves an inconsistent flow over $V$.
\end{lemma}
\begin{proof}
The identity tuple is allowed. Upon coordinatewise multiplication
the payload sum becomes $d_{b_v}(t)+\rho(t)d_{b_v}(t')$,
so \eqref{eq:cross} gives closure. The group is finite. Any value
on one edge extends by matching its tag and solving for the
payload of another edge. Connectedness gives a common tag in any
solution. Summing the rows gives $0=e_0-e_t$, forcing $t=0$.
At zero the identity assignment works. At one the total charge
is $e_0-e_1\ne0$, including when $p=2$.
\end{proof}

\paragraph{Relation to the two-modulus selector.}
The construction in \cite{Duvet} uses a fixed-point-free action
on a space $E$ and the charge
$N_t\lambda=(\rho(t)-I)(\rho(1)-I)^{-1}\lambda$.
Here take $E=\{u\in V:\sum_i u_i=0\}$. A nonzero shift cycles
all $q$ entries, so its fixed points in $E$ are zero since
$p\ne q$. For $b=e_0-q^{-1}\sum_i e_i\in E$ and
$\lambda=(I-\rho(1))b=e_0-e_1$ this gives
\[
     N_t\lambda=(I-\rho(t))b=e_0-e_t .
\]
Thus the nonzero row in \eqref{eq:switch} uses that same charge
on $E$. The complementary line of constant vectors carries a
homogeneous equation. The point of retaining $V$ is that the
first coordinate directly certifies a single public clause.

\subsection{The block for a set of primes}

For each nonempty $J\subseteq\PP$ choose one $q=q(J)\in J$.
Use a fresh copy of $X$ with values $a_e\in\F_q$, and for each
$p\in J\setminus\{q\}$ use a separate copy of \eqref{eq:switch}
with a distinguished edge $f_p$ incident with its charged vertex
$v_0$. Write $\tau_p$ for its tag.
The block has one external parameter $h_J\in\F_q$. Its remaining
rows are
\begin{equation}\label{eq:controller}
 \partial_v a+\ind[v=v_*]\sum_{p\in J\setminus\{q\}}\tau_p
             =\ind[v=v_*]h_J .
\end{equation}
We call these the controller rows. The distinguished row
takes the actual values $g_{f_p}$ as arguments and reads their
quotients. When $J$ is a singleton there are no switches.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 box/.style={draw=highlight,rounded corners=2pt,align=center,minimum height=1.06cm,minimum width=3.75cm,fill=highlight!4}]
\node[box] (p) at (0,.84) {Flow in $\F_3^2$\\forces $\tau_3=0$};
\node[box] (s) at (0,-.84) {Flow in $\F_5^2$\\forces $\tau_5=0$};
\node[box,minimum height=1.5cm] (c) at (6.55,0) {Controller in $\F_2$\\[2pt]$\tau_3+\tau_5=h_J$};
\node (h) at (10.32,0) {$h_J=1$};
\draw[->,thick] (p.east) -- node[above] {$g_{f_3}$} (c.165);
\draw[->,thick] (s.east) -- node[below] {$g_{f_5}$} (c.195);
\draw[->,thick] (h) -- (c);
\end{tikzpicture}
\caption{The block for $J=\{2,3,5\}$ with $q=2$. The boxes show
the consequences obtained by summing the respective rows. The
two shared edge values are variables of the input construction.}
\label{fig:block}
\end{figure}

With the parameter fixed at $h_J=0$ the block has the identity solution. If $h_J=1$ it
is inconsistent. In the latter case any one prime $r\in J$ can
be isolated as follows.
\begin{enumerate}
\item For $r=q$ fix every switch to the identity. This leaves
the controller flow with total charge one.
\item For $r=p\ne q$ fix all other switches to the identity,
the selected tags to one and every controller edge to zero.
The distinguished controller row now holds for every payload on
$f_p$. Exactly the selected flow remains, with total charge
$e_0-e_1$ over $\F_p^q$.
\end{enumerate}
These assignments describe restrictions of domains. They do not
purport to solve the inconsistent residual equations.

\subsection{Choosing the active blocks by one translation}

Use every nonempty $J$, with disjoint internal variables. Put
\[
 K=\prod_{\varnothing\ne J\subseteq\PP}\F_{q(J)},\qquad
 c_f=(f(J))_{J\ne\varnothing}\in K.
\]
Introduce $h,h',h''$ in $K$ and impose
\begin{equation}\label{eq:pin}
 h=h',\qquad h'=h'',\qquad h+h'-h''=c_f .
\end{equation}
In \eqref{eq:controller} use the $J$-coordinate of $h$ for $h_J$.
Thus $h=c_f$. The controller rows are kernels of homomorphisms
with full projections, since one can always solve for a further
flow edge. The same projection property holds in \eqref{eq:pin}.
All relations except its last row are subgroups.
That last row is a translate by $(c_f,0,0)$ of a fixed subgroup.

The system is connected in its incidence graph and inconsistent,
since $f(\PP)=1$. It has $\Theta(m)$ variables and rows, with
bounded arity and occurrence for fixed $\PP$. If $f(S)=0$,
each active $J$ contains some $r_J\notin S$ by monotonicity.
Perform the restriction just described in each active block, set
inactive blocks to the identity, and fix the three variables of
\eqref{eq:pin} to $c_f$. The remaining obstructions are independent
flows in characteristics outside $S$.

\section{Two choices of the common group}\label{sec:binary}

We first encode the source rows by a finite list of binary
full-projection cosets on a group $H$. This list is fixed before
$f$ and the graph size $m$ are chosen. Include all possible rows in
\eqref{eq:pin}. In each construction the graph is connected,
simple, of bounded degree and of size $\Theta(m)$. Only one
edge can require a label depending on $f$.

\subsection{A metabelian group}

Take one factor for each source domain $D$ and one factor for
each direction subgroup $L$ of a source row $cL$, retaining the
ordered coordinate maps of its type. Let $H$ be the product of
these groups. Each domain has Abelian commutator subgroup.
This property passes to products and subgroups, so $H$ is
metabelian. Its prime divisors are precisely $\PP$, since all
singleton blocks occur.

Represent a source variable by a vertex $u$ read on its
$D$-factor. Represent a row by one vertex $x$ read on its
$L$-factor. If its $i$th argument is $u$, impose
\begin{equation}\label{eq:hidden}
 \pi_D(u)=c_i\,\pr_i(\pi_L(x)).
\end{equation}
Both maps before translation are surjective homomorphisms
to $D$, the second by full projection of the row. The preimage
of the diagonal is a subgroup, and translating the first
argument gives \eqref{eq:hidden} with both projections full.
The arguments decoded around $x$ form a tuple of $cL$.
Conversely, a legal tuple $a$ lifts by putting $c^{-1}a$ on
the row factor and the original values on the respective domain
factors, with unused factors set to identity. This lift records
the entire tuple injectively at $x$. In \eqref{eq:pin} only the
first incidence of the translated row needs to change its label.

\subsection{A group without Abelian composition factors}

Let $a$ be a common arity bound. Embed all domain groups in
one non-Abelian simple alternating group $T$, using doubled
regular permutation representations and adding fixed points
as needed. Take $Q=T^a$ and
\[
 H=A_5^Q\rtimes Q,\qquad (q\cdot u)(z)=u(q^{-1}z).
\]
Projection to $Q$ is denoted by $\pi$, and
$\iota(q)=(1,q)$. Both the kernel and quotient are products
of non-Abelian simple groups. Embed a row $cL$ coordinatewise
in $Q$, padding with identities. Continue to denote it by $cL$.

Choose $k_L$ in the base group which equals a fixed nonidentity
element on $L$ and the identity elsewhere. Then
\begin{equation}\label{eq:central}
 \pi(C_H(k_L))=L,\qquad \iota(L)\subseteq C_H(k_L).
\end{equation}
Indeed conjugation by $(u,q)$ moves the nonidentity support to
$qL$. Centralizing therefore requires $q\in L$, and any pure
translation by an element of $L$ preserves the function.

Use three vertices $x,y,z$ per row. For $t=\iota(c)$ impose
\[
 y=x,\qquad z=y,\qquad z=t k_L(t^{-1}x) k_L^{-1}.
\]
The last relation is the graph of conjugation by $k_L$
translated on the left by $(1,t k_L t^{-1} k_L^{-1})$. The triangle forces $t^{-1}x$ to centralize $k_L$.
For an argument vertex $u_i$ link the first coordinate of
$\pi(u_i)$ to coordinate $i$ of $\pi(x)$ by equality.
These links are subgroups with full projections. Equation
\eqref{eq:central} gives exactly the desired quotient condition
on the row. Every variable occurs in a row, so its first
coordinate lies in the correct embedded domain. A legal
tuple lifts by setting $x=y=z$ to its image under $\iota$,
and each argument vertex to the corresponding single value in
the first slot with identity padding and trivial base function.
Only the translated graph in the triangle for \eqref{eq:pin}
depends on $f$.

\paragraph{Properties used below.}
In either network, each source variable can be read from one
vertex and each source row follows from a bounded local subgraph.
A decoder on unused or invalid values can be extended arbitrarily
to the domain, since the local constraints enforce membership.
Conversely, the chosen lift assigns every vertex an injective
encoding of one source value or of one legal source tuple. Its
value can be defined whenever that local tuple is given. It
needs no global solution. This feature will be used in the
lower bound.

\Needspace{11\baselineskip}
\section{Reducing the language to two relations}\label{sec:pack}

We now give a general construction for a list $R_1,\ldots,R_\ell$
of binary full-projection cosets on a finite group $H$.
The input to the construction is a connected labelled graph
with at least one edge, including the networks of
Section~\ref{sec:binary}. Index the list from one even if it
already includes equality. Set $R_0$ to equality and put
\[
 d_0=0,\qquad d_i=2\ell+2i\quad(1\le i\le\ell),\qquad
 D=\{d_0,\ldots,d_\ell\}.
\]
Choose a fixed even $M\ge 8\ell+2$. In $\Z/M\Z$ we have
\begin{equation}\label{eq:intersect}
              D\cap(D+d_i)=\{d_i\}\quad(1\le i\le\ell).
\end{equation}
Indeed a sum of two positive offsets exceeds $4\ell$ and is
strictly below $M$. For $G=H^M$ use the automorphism
$(\sigma x)_j=x_{j-1}$ and just the two relations
\begin{equation}\label{eq:AB}
 A(x,y)\ \Longleftrightarrow\ y=\sigma x,\qquad
 B(x,y)\ \Longleftrightarrow\
      R_j(x_{d_j},y_{d_j})\quad(0\le j\le\ell).
\end{equation}
The first is a subgroup graph. The second is a direct product of
cosets with unrestricted pairs at unused positions. Both have
full projections and direct powers preserve either group property
of Section~\ref{sec:binary}.

\subsection{Selecting a relation by directions}

A path of $M$ edges labelled $A$, traversed from its first
vertex to its last, can implement any even shift $t$ with
$|t|\le M$. Orient the first $(M+t)/2$ edges along the path
and the others against it. The last value is $\sigma^t$ of
the first.

For an old vertex of degree $s$ use a directed $A$-cycle of
length $sM$, with a port every $M$ steps, one per incidence.
All ports carry the same element of $G$, whose coordinate zero
is the decoded old value. For each old edge of type $i$ with
ports $x,y$ add three private paths of length $M$ and two
$B$ edges as in Figure~\ref{fig:port}. The paths impose
\[
 U=\sigma^{d_i}x,\qquad V=y,\qquad W'=\sigma^{-d_i}W,
 \qquad B(U,W),\qquad B(V,W').
\]
The equality at slot zero on the right gives
$y_0=W'_0=W_{d_i}$, so the left relation forces
$R_i(x_0,y_0)$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 v/.style={circle,draw,fill=white,minimum size=7.5mm,inner sep=1pt}]
\foreach \k/\a/\b in {x/0/0,U/3.2/0,W/3.2/-1.65,y/11/0,V/7.8/0}{
 \node[v] (\k) at (\a,\b) {$\k$};}
\node[v] (T) at (7.8,-1.65) {$W'$};
\draw[thick] (x)--node[above] {$A$ path, $+d_i$} (U);
\draw[thick] (y)--node[above] {$A$ path, $0$} (V);
\draw[thick] (W)--node[above] {$A$ path, $-d_i$} (T);
\draw[->,very thick,highlight] (U)--node[left] {$B$} (W);
\draw[->,very thick,highlight] (V)--node[right] {$B$} (T);
\node[below=4pt,highlight] at (5.5,-1.95) {$W_{d_i}=W'_0=y_0$};
\end{tikzpicture}
\caption{An edge of type $i$. Horizontal segments are paths
with the indicated net shifts, read from $x$ to $U$, $y$ to $V$
and $W$ to $W'$. Each vertical arrow is a single constraint.}
\label{fig:port}
\end{figure}

Conversely pack an old value into slot zero of its port vector
and fill the other even slots with identity. Before using a path, copy the value of
each even slot $j$ into the preceding odd slot $j-1$ modulo $M$. Define $U,V$ by their
paths. The two constraints on $W$ use the slots $D$ and $D+d_i$,
respectively. Their only overlap is $d_i$ by
\eqref{eq:intersect}. Put $y_0$ there. This satisfies the
equality and the selected relation for every legal old pair.
At every other required slot the first argument is identity,
so fix a legal second value once and for all by full projection.
Fill the unused even slots with identity and again copy each
even slot to its odd predecessor. This gives $W$, hence $W'$
and all path values. Importantly, $W$ depends injectively on
$y_0$ alone. Every new vertex is an injective function of
just one old endpoint, since all intermediate shifts are bijections.

\subsection{Completing the graph to degree three}

All cycles and paths have even length. Color the ports and
$U,V$ alike, and $W,W'$ with the opposite color. Extending
these colors alternately gives a bipartition. Every vertex has
degree two or three. The graph is simple and connected since
the ports are distinct and all paths have private interiors.

Take a second copy with the two color classes interchanged.
Keep all edge directions within that copy. For every degree-two
vertex add an $A$ edge from it to its copy. The result is
simple, connected, cubic and bipartite. To lift, give every
vertex in the copy the shift by $\sigma$ of its first value.
All $A$ edges hold. At every endpoint of a $B$ edge the
even slots equal their odd predecessors, since the endpoint
shifts used above are even. Thus the copied $B$ edges read
exactly the original pairs. For decoding one simply keeps
the first copy. No condition on the unused slots in an arbitrary
solution was used in decoding.

Each incidence contributes $M$ cycle vertices. Each edge
therefore accounts for $2M$ cycle vertices, $2M$ new vertices
on the outer paths and $M+1$ on the middle path. There are $2(5M+1)$ final vertices per old
edge. Changing one old label can affect only the directions
on two paths and their copies. On each of these four paths
the reversal point ranges over at most $\ell-1$ steps. Hence a
common set of at most $4(\ell-1)$ edges contains all changes.
This proves the fixed-graph and bounded-change assertions of Theorem~\ref{thm:main}.

There is also a counting lower bound on the number of changeable
edges. If there are $L$ laws in \eqref{eq:law}, at least
$\lceil\log_2 L\rceil$ such edges are necessary. For all
sufficiently large graphs, distinct laws must give distinct
orientations, since they disagree on a nonempty $S$ and the
polynomial and exponential bounds are then disjoint.
We do not claim optimality of the bound $4(\ell-1)$.

For the source networks, choose one port in the first copy to
read each source variable. Any single source row, together with
the decoding paths to the chosen ports, uses at most $C M$
vertices for a constant $C$ independent of $M,m$.
Indeed old degrees and the number of old edges needed for that
row are bounded before choosing $M$. Increase $C$ to include
the three rows of \eqref{eq:pin} together. We choose $M$ once
large enough that $CM\le |H|^M=|G|$. This choice still depends
only on the fixed prime list and construction.

\section{Short proofs and the number of messages}\label{sec:upper}

Assume $f(S)=1$ and choose $J\subseteq S$ of minimum size $k$
with $f(J)=1$. Read each source variable at its chosen port.
The notation $[h]$ now includes decoding from that port.
Every local linear identity below follows by
Lemma~\ref{lem:local} on the subgraph for its row. This gives
bounded cost per identity and degree at most $|G|$.

\subsection{One clause per switch}

For $p\in J\setminus\{q\}$ let $T_{e,t}$ denote the indicator
sum for tag $t$ at edge $e$ of its switch. Let $U_e$ denote
the vector of linear forms for the decoded payload.
In characteristic $p$ derive the following vector identities.
The choice of $f_p$ at $v_0$ lets us use the tag at that port
directly.
\[
 \partial_v U=0\quad(v\ne v_0),\qquad
 \partial_{v_0} U=\sum_{t\in\F_q}(e_0-e_t)T_{f_p,t}.
\]
On summing, every edge cancels. The $e_0$ coordinate and
normalization at the port give
\[
       0=\sum_{t\ne0}T_{f_p,t}=1-T_{f_p,0}.
\]
In particular we can publish the single clause
\begin{equation}\label{eq:clause}
 C_p=\bigvee_{\substack{g\in G\\
             \text{decoded tag of }g=0}}X_{v_p,g},
\end{equation}
where $v_p$ is the chosen port for $f_p$. Indeed its falsifying
units set $T_{f_p,0}=0$. The proof of each $C_p$ uses only
input clauses and the units for that certificate.

In characteristic $q$ the received clause $C_p$ forces the
decoded tag to vanish by Lemma~\ref{lem:local}. Derive
$[h_J]=1$ using \eqref{eq:pin}. Add the decoded identities
\eqref{eq:controller} over $\F_q$. The edge terms cancel and
we obtain $0=1$. This also covers $k=1$ with no publications.

Add the $O(m)$
bounded-size rows in a balanced binary tree. Each level costs
$O(m)$ expanded monomials, so total cost is $O(n\log n)$ for
the fixed list.

\noindent\emph{Case proofs.} Query all indicators at the
$k-1$ ports $v_p$. A malformed choice fails locally. A nonzero
tag gives the corresponding single-field switch contradiction.
If all tags are zero the controller suffices. This uses
$O(1)$ nodes and the same cost and degree bounds.

\subsection{Counting certificates}

Suppose a hybrid proof has $j$ publications and $r$ leaves.
Each of these $j+r$ certificates uses just one characteristic.
If $j+r<k$, their union $S'\subseteq S$ is a nonempty false
set. The very same proof is allowed over $S'$. The lower bound
of Section~\ref{sec:hard} therefore gives exponential cost.
Setting $r=1$ gives the necessity of $k-1$ publications for
polynomial-cost flat proofs.

For the explicit-unit convention of Section~\ref{sec:model}
the degree bound $|G|$ is also sharp. Below that degree no
certificate can use a full positive one-hot clause of the input.
Set every indicator to zero and its complementary symbol to one.
This satisfies all other input premises. Follow the corresponding
branch at each query. By soundness each publication on this path
is satisfied, so the leaf cannot refute. This degree argument
depends on writing positive clauses as products and keeping the
original premises intact when path units are added.

\section{A lower bound from local affine tables}\label{sec:lower}

The lower bound must survive clauses mentioning many bits.
Substituting a nonlinear local encoding into expanded PCR lines
could increase their size. We work directly with values of the
final vertices. The following argument specializes the
restriction method of \cite{LiW} to Abelian groups.

\subsection{Tables and conditioning}

Consider a direct encoding with $n$ variables, each with at
most $B_0$ values, and constraints of arity at most two.
For each variable $i$, identify a nonempty subset of its values
with a finite Abelian group $D_i$. The other values will have
zero indicators. No compatibility between the group operations
and the original value names is required.

Fix $2\le v\le n$. A family of \emph{affine tables of radius $v$} assigns to every
$U\subseteq[n]$ of size at most $v$ a nonempty coset
$\calD(U)\subseteq\prod_{i\in U}D_i$. We require
\begin{enumerate}
\item every projection from $\calD(U)$ to a smaller scope $W$
has image exactly $\calD(W)$,
\item each tuple obeys every input constraint supported on its scope.
\end{enumerate}
We may shrink to the singleton tables and choose origins in them.
In these coordinates every singleton table is its entire alphabet.
The order of its direction subgroup divides the original order.

\begin{proposition}\label{prop:local}
Suppose all $|D_i|$ are coprime to every prime of $S$. If such
tables exist through radius $v$, every hybrid refutation of
cost $s$ over $S$ satisfies
\[
                \log(2+s)\ \ge\ c_{B_0}\,v^2/n
\]
for a positive constant depending only on $B_0$.
\end{proposition}

To condition on a tuple of $\calD(J)$, take the fiber at that
tuple in $\calD(U\cup J)$ and project to $U$ for
$|U|\le v-|J|$. Projection onto smaller scopes stays exact by
lifting a tuple together with its pins. Intersections with the
pins and projections preserve cosets. We retain pinned coordinates
as constants and again recenter all singleton tables. Their new
direction groups are subgroups of the previous ones, preserving
coprimality.

\subsection{Testing a derivation by characters}

Work after any such conditionings. Assume the remaining radius
is at least $3b$ for an integer $b\ge2$. In a field of allowed
characteristic extend scalars to an algebraic closure. On the
product of the current singleton groups the characters form a
basis of functions. This follows by decomposing each group into
cyclic factors and using the distinct roots of unity of their
orders. The same holds for every subgroup.

Write $R_b$ for the span of functions of at most $b$ coordinates.
The sum may involve arbitrarily many coordinates in total.
This space has as basis the product characters with support at most $b$,
where a support records the nontrivial factors. For these characters
put $\chi\sim\psi$ when for some scalar $c$,
\begin{equation}\label{eq:ratio}
 \chi=c\psi\quad\text{on }\calD(\supp\chi\cup\supp\psi).
\end{equation}
The scalar is unique and nonzero. A union of three supports
has size at most $3b$. Lifting to this union and projecting
back proves transitivity with multiplication of scalars.
Choose a representative in each class. Map $\chi$ to $c$ times
the basis vector of its class when \eqref{eq:ratio} holds with
that representative, and denote the kernel by $N_b$.

\begin{lemma}\label{lem:kernel}
The constant $1$ is outside $N_b$. A function on $U$ with
$|U|\le b$ lies in $N_b$ exactly when it vanishes on $\calD(U)$.
If $F\in N_b$ and $z$ is any unary function with $zF\in R_b$,
then $zF\in N_b$.
\end{lemma}
\begin{proof}
The first assertion is immediate. Restrict the expansion of a
function on $U$ to the coset $\calD(U)$. Two characters there
are proportional exactly when they have the same restriction to
its direction subgroup, equivalently when \eqref{eq:ratio}
holds by exact projection. Distinct characters of that subgroup
are linearly independent. Thus vanishing is precisely the
weighted cancellation in each class.

Let $z$ be nonconstant on coordinate $i$. No character in
the expansion of $F$ with a nonzero coefficient can have
support of size $b$ omitting $i$. Otherwise multiply it by
any nontrivial character with nonzero coefficient in $z$.
The resulting support has size $b+1$. Its factors away from
$i$ determine the original character uniquely, since any other
contributor involving $i$ already would have support $b+1$.
This contradicts $zF\in R_b$.

Within each class, pair terms of $F$ with a member actually
present there. The weighted cancellation expresses $F$ as a
sum of scalar multiples of $\chi-c\psi$ using only characters
present in $F$. Multiplying such a difference by a character
on $i$ keeps both supports within $b$. The same ratio holds on
the old union enlarged by $i$, of size at most $2b+1$, and
projects to the new union. Every resulting difference therefore
lies in $N_b$. Constants cause no difficulty.
\end{proof}

\subsection{One restriction for the entire proof}

For $v\ge24$ set $t=\lfloor v/2\rfloor$ and
$b=\lfloor v/12\rfloor$. List each monomial of every written
line of every certificate, each $P_C$ for a publication, and at
each node $\nu$ the product $p_\nu$ of the symbols asserting its
path units. Thus $p_{\rm root}=1$ and the number $L$ of products
is at most $s$ by our cost convention. A path contributes one product per node regardless
of length.

Evaluate every factor on the current singleton tables.
Call a product dead if some factor is identically zero.
Otherwise call it live and count as active each coordinate
having a nonconstant factor. A live product need not be
nonzero on a legal tuple. Under conditioning, a dead product
stays dead and active sets can only shrink.

Choose a uniformly random coordinate $t$ times, with replacement.
At each step pin it to a uniformly random value in its current
singleton table. While a given product is live with more than
$b$ active coordinates, the next choice selects an active
coordinate with probability at least $(b+1)/n$. Since our factors are
Boolean symbols, some value there kills a nonconstant factor, so the conditional probability of
killing the product is at least $(b+1)/(B_0 n)$.
A product that ends live with more than $b$ active coordinates
must have stayed in this state at every step. Multiplying the
conditional survival bounds and taking a union bound, we see
that if
\begin{equation}\label{eq:restrict}
             L\exp\bigl(-t(b+1)/(B_0 n)\bigr)<1,
\end{equation}
there is a conditioning under which every live product has
at most $b$ active coordinates. Fix it. The radius left is
at least $6b$. Use active sets at this stage in the following
tests.

\subsection{Why a publication cannot fail}

A node is viable if its path product is live and equals one
somewhere on the table of its active set. A publication of
$C$ at $\nu$ passes if one of $p_\nu,P_C$ is dead or their
product vanishes on the table of the union of their active sets.
The latter scope has size at most $2b$.

Take a first failing publication in an order respecting ancestry
and the lists at each node. Condition on a witnessing tuple on
that union, making both products one. Alternatively, if every
publication passes and a leaf is viable, condition on a tuple
making its path product one. In either case the pinned set $J$
has size at most $2b$, leaving radius at least $4b$.

All current path units, and in the first case the proposed clause's
falsifying units, now hold identically. Each earlier available
publication holds locally. Only entries at ancestors and earlier
entries at the same node can be used. Their path products are
subproducts of the present one and now equal one. For each such
entry adjoin $J$ to its two earlier active sets and use its test,
involving at most $4b$ coordinates before this last conditioning.
Exact projection shows that its falsity product vanishes on
the remaining active scope. Dead falsity products stay zero.
The same reasoning uses the original scopes for input clauses.
Simplifying by path units makes no difference, since factors
for deleted false literals become one.

Every evaluated PCR line belongs to $R_b$, as each surviving
monomial now has support at most $b$. Boolean and complementary
axioms vanish identically. All other premises vanish on tables
of size at most $b$ or are identically zero. By
Lemma~\ref{lem:kernel}, linear combinations and multiplication
by a single symbol keep the lines in $N_b$. Hence no such
certificate ends in $1$, in whichever allowed field was chosen.

This excludes both a first failing publication and a viable
leaf. Yet the root is viable. At a viable internal node extend
a witnessing tuple to the coordinate queried, if necessary,
and follow its bit value. The child path product equals one
there and the tuple projects onto its active scope. Thus a
viable leaf exists, contradicting \eqref{eq:restrict}. It follows
that
\[
 \log(2+s)\ge\log L\ge\frac{t(b+1)}{B_0 n}
      \ge\frac{v^2}{36B_0 n},
\]
since $t\ge v/3$ and $b+1\ge v/12$. For $v<24$ use
$v^2/n\le v\le23$ and $\log 2>23/36$. This proves
Proposition~\ref{prop:local} with $c_{B_0}=1/(36B_0)$.

\section{Why missing a required prime costs exponentially}\label{sec:hard}

Suppose $f(S)=0$. Use the restrictions at the end of
Section~\ref{sec:source}. Each remaining flow has alphabet a
vector space over one missing prime. We construct the tables of
Proposition~\ref{prop:local} on the final vertices.

\begin{lemma}\label{lem:defect}
On the disjoint residual flows there are projective nonempty
affine tables through radius $\lfloor\eta m\rfloor$ for a
constant $\eta>0$. Every flow row holds whenever its incident
edges are included.
\end{lemma}
\begin{proof}
Take $0<\eta<\min\{\gamma,1/4\}$. In a copy of $X$, deletion of a set $F$
of at most $\eta m$ edges leaves a unique component with more
than $3m/4$ vertices. Otherwise a component of size at least $m/4$ would itself
violate the cut bound. If all components are smaller, take them
in any order until their union first reaches $m/4$. This union
has size less than $m/2$ and again violates the cut bound.

Subtract the total charge at a vertex of that large component
and project all solutions of the corrected system to $F$.
The result is nonempty and affine. Moving the correction along
a path avoiding $F$ leaves the projection unchanged, since one
can add the corresponding path flow in either direction.
For nested sets of deleted edges the larger deletion has its
large component inside the previous one. A common correction
point proves exact projection. A vertex with its entire star in
$F$ is isolated after deletion, so its own row was unchanged.
Take the product over the copies.
\end{proof}

\begin{lemma}\label{lem:lift}
The final vertices have affine tables of radius $\Omega(m)$
with singleton groups of orders coprime to all primes in $S$.
\end{lemma}
\begin{proof}
For a source variable the chosen value is fixed or an injective
function of a single residual edge. For a source row the tuple
records exactly its varying arguments. In a hard row they are
the incident edges of one flow. In the controller row of a
selected switch the only possible variation is the free payload
of $f_p$, and every payload is legal since the tag is fixed.
All other rows outside the residual flows are constant.
Thus each row tuple records injectively a bounded list of edges
and is legal on their table. Repetitions, if any, can be removed
from the list.

At the first binary encoding, an old vertex records one of
these values or tuples injectively. In the encoding by $A,B$,
even the middle paths record a single old endpoint injectively,
as checked in Section~\ref{sec:pack}. It follows that each final
vertex $i$ has a list $E_i$ of at most $a_0$ residual edges,
for a fixed $a_0\ge1$, and its value is an injective function
of their legal tuple. A constant uses the empty list.

For $U$ of size at most $\lfloor\eta m/a_0\rfloor$ take the
table of Lemma~\ref{lem:defect} on
$E(U)=\bigcup_{i\in U}E_i$ and record the tuples on each $E_i$.
In these names the map is simply projection and repetition of
coordinates. Its image is affine, including when two lists
overlap. Relabel each singleton by translating its affine table
to its direction group, using independent origins. Its order
divides a product of powers of missing primes. Exact projection
follows from $E(U)\subseteq E(U')$ for $U\subseteq U'$.

To check a binary edge it suffices by exact projection to
check its two-vertex table. We need no extra space at the
largest scopes. Enlarge the edge
lists of its endpoints to include all arguments of the old
row needed to verify it. This takes boundedly many additional
edges. For large $m$ the two lists together with these extra
edges are within the original radius, and every pair in the
two-vertex table extends to them. The source row is then legal.
The chosen local lifts satisfy all its links, the two path
tests and their copies. Edges of a variable cycle and matching
edges obey their shift relations identically. Thus the tables
satisfy every supported input constraint.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The number of vertices is $n=\Theta(m)$ and every domain has
the fixed size $|G|$. By Lemma~\ref{lem:lift} and
Proposition~\ref{prop:local}, $\log(2+s)=\Omega(m)$ for every
hybrid proof on a false set. Section~\ref{sec:upper} now gives
both message bounds as well as the case construction. The
number of possible functions and available subsets for fixed
$\PP$ is finite, so the constants are uniform.
\end{proof}
\begin{remark}
The construction gives the same bounds if each method may
choose any field in its allowed characteristic. The upper
bounds use the prime subfields. The character test in each
certificate already passes to an algebraic closure.
\end{remark}

\section{Why one relation or degree two is insufficient}\label{sec:sharp}

We prove both parts of Theorem~\ref{thm:limits}.
Here size is measured in vertices plus edges.

\subsection{A single relation}

Let $R$ be one full-projection coset on $H$. Allow loops
and repeated directed edges in intermediate networks.
There are a group $Q$, surjective homomorphisms
$\alpha,\beta:H\to Q$ and $t\in Q$ such that
\begin{equation}\label{eq:stub}
 R(x,y)\quad\Longleftrightarrow\quad \alpha(x)=t\beta(y).
\end{equation}
Indeed for the direction subgroup $L$ take
$N=\{x:(x,1)\in L\}$, which is normal by surjectivity on
the first side. Use $Q=H/N$, take $\alpha$ to be the quotient
map and let $\beta(y)$ be the common coset $xN$ of partners
of $y$ in $L$. Multiplication in $L$ gives a homomorphism,
and each fiber consists of all partners. Translating $L$
by $(a,b)$ gives \eqref{eq:stub} with
$t=\alpha(a)\beta(b)^{-1}$.

If $|Q|=|H|$, the relation is the graph of a permutation.
On an inconsistent component choose a root and propagate its
indicators along a spanning tree, using the permutation or
its inverse. For each possible root value some edge disagrees
with the resulting assignment. This forces the corresponding
root indicator to vanish. Summing the exclusions contradicts
normalization.

Otherwise introduce two positions $O_v,I_v$ for each vertex,
carrying respectively $\alpha(x_v)$ and $t\beta(x_v)$.
Identify $O_u$ with $I_v$ along every old arc $u\to v$.
Use the equivalence classes as vertices over $Q$, including
isolated positions, and insert one arc $[O_v]\to[I_v]$
per old vertex, all with relation
\[
        R'=\{(\alpha(a),t\beta(a)):a\in H\}.
\]
This is a full-projection coset. Solutions project to solutions.
Conversely the new arc at each old vertex permits an independent
choice of a witnessing $a$. Thus inconsistency is preserved
and the group order strictly decreases.

To see the linear proof bound, maintain linear value indicators
at each current vertex, summing to one, with pairwise products
zero for different values and forbidden products zero on edges.
Every indicator is the sum over a fiber of the original indicators
of one vertex. For the two positions sum the indicators over the
respective fibers. Along an identification, these sums agree for
each value of $Q$. Multiply each side by the other vertex's
normalization and discard all mismatched pairs. Propagate the
equalities on a spanning forest and choose one representative
per class. For a new forbidden product transport both factors to
the two positions of the old vertex producing that arc. The
fibers there are disjoint, proving the product zero. These
steps also cover coincident classes. Products by linear forms
use one multiplication per symbol and summation. In the
permutation case the same equalities propagate indicators, and
a disagreeing edge kills the square of a root indicator, equal
to the indicator by normalization and exclusions.

This simulation uses no additional PCR variables.
Each operation has bounded degree and cost on the fixed alphabet.
Each stage uses linearly many operations, and the number of
stages is bounded in terms of $|H|$ alone.

\subsection{Paths and cycles}

A simple graph of maximum degree two has only isolated vertices,
paths and cycles. Take an inconsistent component and order it
as a path, setting aside the closing edge of a cycle. For each
start value $a$ propagate forbidden pairs of the start value and
a current value, starting with pairwise exclusions at the first
vertex. If $b$ at the next vertex has no reachable predecessor,
multiply the start and next indicators by the normalization of
the current vertex. Each summand vanishes by an already forbidden
pair or the edge relation. At the last vertex exclude the
remaining pairs by the closing edge, if present. Normalization
then excludes $a$. There are constantly many pairs per step,
and the propagation uses degree at most three after deriving the
normalizations. This completes the proof of Theorem~\ref{thm:limits}.

\section{The Abelian obstruction}\label{sec:abel}

Theorem~\ref{thm:abelian} covers even Abelian groups whose orders involve extra primes. A contradiction in
an available primary component gives a direct proof in its own
characteristic. When all available components are consistent,
we use the local test on the remaining components.

\subsection{A direct proof in the primary characteristic}

For a general result on bounded-scope Nullstellensatz
representations for $p$-group constraints see
\cite[Theorem~2.4]{Goel}. We include an elementary coefficient
argument for the Abelian case on the direct encoding.

\begin{lemma}\label{lem:primary}
For a fixed finite Abelian group, if projecting a coset network
to its $p$-primary component gives an inconsistent system,
the original binary network has a polynomial-cost bounded-degree
PCR refutation over $\F_p$.
\end{lemma}
\begin{proof}
Write $P$ for that component and $d=p^a$ for its exponent.
In additive notation the projected row $C$ is equality to a
specified value in a quotient of its product of domains by the
row subgroup. Take the product of all these quotients and the
homomorphism into it from $P^n$ given by the row maps.
The prescribed vector is outside the image. In the quotient by
the image choose a homomorphism to $\Z/d\Z$ nonzero on the
prescribed class. It exists by cyclic decomposition and the
exponent bound.

Restricting the resulting separating map to individual row
factors gives additive maps $\lambda_{Ci}:P\to\Z/d\Z$ and scalars
$b_C$ with
\[
  \sum_{i\in C}\lambda_{Ci}(x_i)=b_C\ \text{on row }C,
  \qquad \sum_{C\ni i}\lambda_{Ci}=0,\qquad
  \sum_C b_C\ne0 .
\]
Here $x_i$ denotes the primary projection of a value. The middle
identity holds as an identity of homomorphisms because the
separating map annihilates the image of $P^n$.
We need to sum these equations without dividing by $p$.

Use $u=1+z$ in $\F_p[z]/(z^d)$ only as notation for $d$
coefficients. Its order is $d$, since $u^d=1$ and
$u^{d/p}=1+z^{d/p}\ne1$. Form the incidence factors
\[
 F_{Ci}=1+\sum_{g\in G}X_{i,g}
                  \bigl(u^{\lambda_{Ci}(g_p)}-1\bigr)
\]
where $g_p$ is the primary projection. For one row the product
of its factors is $u^{b_C}$ on legal pairs. Each coefficient
identity follows by expanding in pair indicators. Specifically,
use the two normalizations to expand the constant and every
single indicator in the difference as sums of pair monomials.
The legal coefficients vanish and the forbidden monomials
are premises. For a fixed variable the product of its
incident factors equals $1$ under the one-hot constraints, since
the maps there sum to zero. Even at unbounded occurrence this
identity has a short coefficient proof. The coefficient of
$z^j$ has degree at most $j$ and includes at most $j$ selected
incidences in each term. Reduce its products at that vertex by
idempotence and pairwise exclusions and evaluate on the normalized
indicators.

Now expand the product of all factors, replacing one row at a
time by its prescribed power of $u$, and separately replacing one variable
at a time. Each step uses the corresponding coefficient equations
multiplied by the coefficients of the remaining product. Those
coefficients have polynomially many terms and bounded degree
because $j<d$ is bounded and every factor has constant coefficient
one. Multiplication by an expanded polynomial is simulated one
monomial at a time. The two computations give
$u^{\sum_C b_C}=1$. A nonzero coefficient of their difference
gives a refutation over $\F_p$.
\end{proof}

\subsection{When the available components are consistent}

Every subgroup of a finite Abelian group splits over its primary
components, since each primary projection is multiplication by
a suitable integer. This also splits every coset. Fix solutions
on the primary components for all $p\in S$ when possible and
let $D$ be the product of the other components. The projected
network on $D$ is inconsistent.

For $2\le w\le n$, start with all assignments on each set of
at most $w$ vertices that obey its internal projected edges.
For each inclusion $U\subset W$ of such scopes repeatedly
intersect the table on $U$ with the projection from $W$ and
the one on $W$ with the inverse image from $U$. Stop when
no table changes. Nonempty tables stay cosets, since intersections,
projections and inverse images have this property. If they all
survive, the result is a projective family. Append the fixed
solutions on the available components. The singleton orders
then divide $|D|$, so Proposition~\ref{prop:local} applies.

Let $w$ be the least radius at least two for which a table is
empty. It exists by inconsistency at radius $n$. For a hybrid
proof of cost $s$ the result at $w-1$ gives
\begin{equation}\label{eq:smallw}
 w=O\bigl(1+\sqrt{n\log(2+s)}\bigr),
\end{equation}
with the case $w=2$ immediate.

For completeness, the deletions give a single-field proof on
the original input. For every excluded projected tuple on $U$
derive the vanishing of the full tuple monomial for each lift
to $G^U$. An initial violation contains a forbidden pair.
Deletion by inverse image uses multiplication by missing
indicators. For deletion by projection, all extensions to $W$
are already excluded. Sum the equations for all full extensions
of a given lift and use normalization on $W\setminus U$.
An empty table gives $1=0$ by the same summation. These
derivations work over any field.

The count of tuples, rather than just the radius, matters for
subexponential costs. Over all scopes together the number of
possible full tuples is
\[
 T_w=\sum_{i=0}^w\binom ni |G|^i
       \le (w+1)\left(\frac{en|G|}{w}\right)^w .
\]
Indeed $(en|G|/x)^x$ is nondecreasing on $0<x\le n$.
Each excluded lift needs only one derivation. Choose one
witnessing inclusion for each deletion, in chronological order.
A projection step uses at most $T_w$ extensions. To sum them,
eliminate one vertex at a time by multiplying its normalization
by the monomial on the other vertices and adding the relevant
vanishing equations. At every intermediate scope there are at
most $T_w$ monomials to process, even if all are written out.
Allowing a polynomial number of operations in $n,T_w$ per
deletion therefore suffices. Since $T_w\ge n$, the resulting
single-field cost is at most
\begin{equation}\label{eq:entropy}
             \exp\!\bigl(O_G(w\log(en/w))\bigr).
\end{equation}

If $\log(2+s)=o(n)$ then $w=o(n)$ by \eqref{eq:smallw}.
Now $(w/n)\log(en/w)\to0$. For polynomial $s$ the explicit
bound is $\exp(O_G(\sqrt n\,(\log(2+n))^{3/2}))$.
If some available primary projection was inconsistent instead,
Lemma~\ref{lem:primary} gives polynomial cost in that
characteristic. Taking the minimum separately on each instance
combines these cases. Conversely any single-field refutation
is a one-node hybrid proof up to the cost of its node. This
proves \eqref{eq:subexp}.

\subsection{Which laws have an exponential gap?}

Put $T=\{p\in\PP:f(\{p\})=1\}$. Suppose $f(S)=1$ but
$S\cap T=\varnothing$. Every singleton in $S$ has exponential
cost on all sufficiently large members. Since $S$ is finite,
the same is true of their minimum, contrary to
\eqref{eq:subexp}. Taking $S=\PP$ gives $T\ne\varnothing$.
Monotonicity now gives exactly \eqref{eq:or}.

Conversely keep only the singleton blocks of
Section~\ref{sec:source}, one for each prime. In \eqref{eq:pin}
take $K=\prod_{p\in\PP}\F_p$ and replace $c_f$ by the vector
$c_T$ whose $p$-coordinate is $\ind[p\in T]$. There are no
switches. The domains and row subgroups are Abelian. Both the
product encoding of Section~\ref{sec:binary} and the power in
Section~\ref{sec:pack} preserve this property. The groups,
relations, graph and edge labels are independent of $T$, since
only the translation of the last pin row changes.
If $S$ meets $T$, one available flow alone gives a proof of
cost $O(n\log n)$. Otherwise every active flow is in a missing
characteristic, so Sections~\ref{sec:lower} and \ref{sec:hard}
give the exponential bound. This proves Theorem~\ref{thm:abelian}.

\subsection{Why eventual hardness matters}\label{sec:often}

\begin{corollary}\label{cor:often}
Replace the lower bound for each nonempty false set by an
exponential lower bound on some infinite subsequence, possibly
different for different sets. Then every law \eqref{eq:law}
is realizable over one fixed Abelian group with the same two
relations and labelled graphs as in the preceding construction.
Every true set has a single-field proof of cost $O(n\log n)$
on each instance, with the field allowed to depend on the instance.
\end{corollary}
\begin{proof}
List the inclusion-maximal false sets $U$ and cycle through
the list as the graph order increases. At a step assigned to $U$
use the disjunction for $T=\PP\setminus U$, which is nonempty.
A true $S$ cannot be contained in $U$, so it meets this $T$.
Every false $S$ is contained in at least one listed $U$, and
therefore misses the corresponding $T$ infinitely often.
\end{proof}

For instance, alternate $T=\{2\}$ and $T=\{3\}$ on the list
$\PP=\{2,3\}$. Together the two available characteristics
always suffice without sharing a clause. Each one alone faces
exponential cost on every other instance. Thus one cannot move
the minimum in \eqref{eq:subexp} outside the asymptotic statement.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{4pt}

\bibitem{ABRW}
M. Alekhnovich, E. Ben-Sasson, A. A. Razborov and A. Wigderson.
Space complexity in propositional calculus.
\emph{SIAM J. Comput.} \textbf{31} (2002), 1184--1211.
\doi{10.1137/S0097539700366735}.

\bibitem{BG}
C. Berkholz and M. Grohe.
Linear Diophantine equations, group CSPs, and graph isomorphism.
In \emph{SODA 2017}, 327--339.
\doi{10.1137/1.9781611974782.21}.
Full version at \href{https://arxiv.org/abs/1607.04287}{arXiv:1607.04287}.

\bibitem{Wreath}
D. Bernhardt, A. C. Niemeyer, F. Rober and L. Wollenhaupt.
Conjugacy classes and centralisers in wreath products.
\emph{J. Symbolic Comput.} \textbf{113} (2022), 97--125.
\doi{10.1016/j.jsc.2022.02.005}.

\bibitem{Boll}
B. Bollob\'as. The isoperimetric number of random regular graphs.
\emph{European J. Combin.} \textbf{9} (1988), 241--244.
\doi{10.1016/S0195-6698(88)80014-3}.

\bibitem{BD}
A. Bulatov and V. Dalmau.
A simple algorithm for Mal'tsev constraints.
\emph{SIAM J. Comput.} \textbf{36} (2006), 16--27.
\doi{10.1137/050628957}.

\bibitem{BGIP}
S. Buss, D. Grigoriev, R. Impagliazzo and T. Pitassi.
Linear gaps between degrees for the polynomial calculus modulo distinct primes.
\emph{J. Comput. System Sci.} \textbf{62} (2001), 267--289.
\doi{10.1006/jcss.2000.1726}.

\bibitem{Duvet}
\emph{Cohomological $k$-consistency on group coset-CSPs}.
Research draft dated 23 November 2026, author not specified.
\href{https://github.com/Duvet05/cohomological-consistency/blob/paper-draft/paper.tex}{Duvet05/cohomological-consistency, branch paper-draft, paper.tex},
subsections on the group section and the or-template.
Accessed 28 December 2026.

\bibitem{Goel}
D. Goel. Cohomological $k$-consistency decides coset CSPs over
all finite solvable groups. Preprint, 2026.
\href{https://hexagonmath.org/2612.00186v3}{Hexagon 2612.00186v3}.

\bibitem{Kazda}
A. Kazda. Maltsev digraphs have a majority polymorphism.
\emph{European J. Combin.} \textbf{32} (2011), 390--397.
\doi{10.1016/j.ejc.2010.11.002}.

\bibitem{LiM}
Y. Li. Method bases and genuine cooperation in polynomial calculus.
Preprint, 2026. \doi{10.5281/zenodo.25683779}.
\href{https://hexagonmath.org/2612.09235v1}{Hexagon 2612.09235v1}.

\bibitem{LiW}
Y. Li. Synchronized algebraic width, case rank, and the power of
clause exchange. Preprint, 2026.
\href{https://hexagonmath.org/2612.09224v1}{Hexagon 2612.09224v1}.

\bibitem{LP}
M. Lichter and B. Pago.
Limitations of affine integer relaxations for solving constraint
satisfaction problems. In \emph{ICALP 2025}, LIPIcs
\textbf{334}, article 166.
\doi{10.4230/LIPIcs.ICALP.2025.166}.

\bibitem{SS}
N. Samaras and K. Stergiou.
Binary encodings of non-binary constraint satisfaction problems:
Algorithms and experimental results.
\emph{J. Artificial Intelligence Res.} \textbf{24} (2005), 641--684.
\href{https://arxiv.org/abs/1109.5714}{arXiv:1109.5714}.
\end{thebibliography}
\endgroup
\end{document}